\documentclass[11pt]{article}
\usepackage{iftex}
\ifPDFTeX
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{XCharter}
\usepackage[latin,english]{babel}
\else
\usepackage{fontspec}
\usepackage{polyglossia}\setmainlanguage{english}\setotherlanguages{latin}
\fi
\usepackage{microtype}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{setspace}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{pgfplots}\pgfplotsset{compat=1.16}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\usepackage[most]{tcolorbox}

\newtcolorbox{statement}[1][]{enhanced, breakable, colback=white, colframe=black!55, boxrule=0.6pt, arc=0pt,
  left=6pt, right=6pt, top=3pt, bottom=3pt, before skip=8pt, after skip=8pt,
  title={#1}, coltitle=black, colbacktitle=black!6, fonttitle=\small\bfseries}
\theoremstyle{plain}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}

\newcommand{\leancommit}{e659750}
\newcommand{\lean}[2]{\href{https://github.com/Commutator-IO/EulerArchivesProofs/blob/\leancommit/Euler/#1/#2.lean}{\texttt{Euler/#1/#2.lean}}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newcommand{\decl}[1]{\nolinkurl{#1}}
\newcommand{\q}[1]{«\,#1\,»}
\newcommand{\la}[1]{\textlatin{\emph{#1}}}

\newcommand{\Ph}{\Phi}

\title{Euler and the equation \texorpdfstring{$2^n = x^2 + 7$}{2\^{}n = x\^{}2 + 7}\\ (E683, 1777)}
\author{Michel Hua\\[2pt]\small Commutator, Paris, France\\\small\href{mailto:michel@commutator.io}{michel@commutator.io}\thanks{ORCID 0009-0002-8304-0683. This text, the transcription it reads and the Lean proofs it cites were written by Claude Opus~5.5 (Anthropic) under the author's direction.}}
\date{13 December 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent In a memoir presented to the St Petersburg Academy on 13 January 1777 and printed in 1795
(Eneström number E683), Euler looks for the powers $N^\lambda$ of a number $N = a^2 + nb^2$ that
take the form $x^2 + ny^2$ with $y$ (or $x$) as small as possible. His method is to expand
$\pi/\Phi$, where $\tan\Phi = b\sqrt n / a$, in a continued fraction and to try the numerators of
its convergents as exponents. His second example is $N = 2$, $n = 7$. The numerators $1, 2, 3, 5, 13$ of
its first five fractions, plus two, are the exponents $3, 4, 5, 7, 15$ of the five powers of two
of the form $x^2 + 7$
(Euler works out two of them), and on the ground of the quotients that follow Euler says
that no higher power of two has this form. This is the equation that Ramanujan proposed in 1913
and Nagell solved in 1948. We read what Euler computes and what he states, and put his method
into modern terms. We prove, also in Lean, that for every solution the exponent minus two is the
numerator of a convergent, as Euler asserts, and we say which parts are checked by machine. This
is a necessary condition only and does not exclude further solutions. Euler rests his statement of completeness on the size of a few partial quotients, and calls
it a safe conclusion, not a proof.
\par\medskip\noindent\textit{2020 Mathematics Subject Classification.} 11D61; 01A50, 11A55.\par
\noindent\textit{Keywords.} Euler, E683, Ramanujan--Nagell equation, continued fractions,
history of number theory, Lean.
\end{abstract}

\section{Introduction}

In 1913 Ramanujan sent to the \emph{Journal of the Indian Mathematical Society} a question
(no.~464) stating that $2^n - 7$ is a perfect square for $n = 3, 4, 5, 7, 15$, and asking for
other values~\cite{ramanujan,ramanujan-cp}. A solution by Sanjana and Trivedi was printed in the
same volume~\cite{ramanujan}. Nagell proved in 1948 that there are no others: the
equation
\begin{equation}\label{eq:rn}
x^2 + 7 = 2^m, \qquad x, m \ge 1,
\end{equation}
has exactly the five solutions
\[
1 + 7 = 2^3,\quad 9 + 7 = 2^4,\quad 25 + 7 = 2^5,\quad 121 + 7 = 2^7,\quad 181^2 + 7 = 2^{15}.
\]
His proof, a solution of the same problem set by Ljunggren in 1943~\cite{ljunggren}, appeared in
Norwegian~\cite{nagell1948} and was republished in English in
1961~\cite{nagell1961}. The equation is now called the Ramanujan--Nagell equation.

Euler met the same equation in 1777. In E683, \la{De singulari genere quaestionum Diophantearum et
methodo maxime recondita eas resolvendi}~\cite{e683,archive,oo}, he takes it as his second worked
example. He finds the solutions with $m = 7$ and $m = 15$ by a method of continued fractions, and
he states that there are no solutions with larger~$m$. The memoir was transcribed for this note from
the scan of its first printing~\cite{archive}. All page
numbers below are those of that printing, \emph{Nova Acta Academiae Scientiarum Imperialis
Petropolitanae}~9 (1791, printed 1795), pp.~3--18.

The note has four parts and an appendix.
\begin{itemize}
\item Section~\ref{sec:method} gives Euler's method in modern notation, with his first example,
$3^\lambda = A^2 + 2B^2$.
\item Section~\ref{sec:seven} reads what Euler computes and states for $2^\lambda = x^2 + 7y^2$,
and sets it beside the Ramanujan--Nagell theorem. Euler's claim that his method finds every
case with $y = 1$ is true for this equation (Proposition~\ref{prop:convergent}). His claim
that no further case exists is true, by Nagell's theorem, but his argument for it covers only the
partial quotients he computed.
\item Section~\ref{sec:checked} lists what was checked by machine: Lean statements and Python
recomputations.
\item Section~\ref{sec:lit} reports what we found, and did not find, on E683 in the literature.
The search is incomplete, and the note makes no claim of priority.
\item Appendix~\ref{sec:table} runs Euler's test of §.~17 on the exact quotients.
\end{itemize}
The note, the transcription it reads and the Lean files it cites were written by Claude Opus~5.5
(Anthropic) under the author's direction. The author checked twelve passages of the transcription,
those the note relies on, against the scan, and the transcription was compared with the reprint in
the \emph{Opera Omnia}~\cite{oo}.

\section{Euler's method in E683}\label{sec:method}

\paragraph{The problem (§§.~1--5, pp.~3--6).} Euler starts from the composition identity
\[
(a^2 + nb^2)(c^2 + nd^2) = (ac - nbd)^2 + n(ad + bc)^2,
\]
so that every power of $N = a^2 + nb^2$ again has the form $x^2 + ny^2$. He asks for the powers in
which $y$, or else $x$, is as small as possible, ideally~$1$ (§.~2). He requires $x$ and $y$ to be
coprime, since otherwise $N^{\lambda+2} = (Nx)^2 + n(Ny)^2$ gives trivial solutions (§.~3).
Following him, write
\[
(a + b\sqrt{-n})^\lambda = A_\lambda + B_\lambda\sqrt{-n}, \qquad
N^\lambda = A_\lambda^2 + nB_\lambda^2 .
\]
The \q{general problem} of p.~5 asks for the $\lambda$ with $B_\lambda = \pm1$, or, failing that,
with $|B_\lambda|$ least.

\paragraph{The angle (§§.~6--9, pp.~6--8).} Put $a + b\sqrt{-n} = \sqrt N(\cos\Ph + i\sin\Ph)$,
that is, $\tan\Ph = b\sqrt n/a$. Then, by de Moivre's formula,
\begin{equation}\label{eq:AB}
A_\lambda = N^{\lambda/2}\cos\lambda\Ph, \qquad
B_\lambda = \frac{N^{\lambda/2}\sin\lambda\Ph}{\sqrt n}.
\end{equation}
For $B_\lambda$ to be small, $\sin\lambda\Ph$ must be small, so $\lambda\Ph$ must be close to a
multiple $i\pi$ of~$\pi$; then $\lambda/i$ is close to $\pi/\Ph$. Euler therefore expands
$\pi/\Ph$ in a continued fraction and takes the numerators of its convergents as candidate
exponents and the denominators as~$i$ (§.~9). He notes in §.~8 that the factor $N^{\lambda/2}$
grows, so that a good approximation need not give a small $B_\lambda$ once $\lambda$ is large, and
he says that all the cases with $B = 1$ must surely be found in this way (\q{certe reperiri
debere}, §.~8, p.~8). Section~\ref{sec:seven} proves this for the case $N = 2$, $n = 7$.

Euler computes the angle with seven-figure logarithm tables, converts it to seconds of arc, and
runs Euclid's algorithm on the integer ratio of $\pi = 648000''$ (times $100$) to $\Ph$ in
hundredths of a second (§.~11). He then reads $A_\lambda$ and $B_\lambda$ off~\eqref{eq:AB} by
logarithms.

\paragraph{The companion problem (§§.~19--23, pp.~15--18).} To make $A_\lambda$ small one needs
$\lambda\Ph$ close to an odd multiple of $\pi/2$, that is $2\lambda/(2i+1)$ close to $\pi/\Ph$.
Euler keeps the convergents with an even numerator and an odd denominator, and adds the
\q{secondary} fractions obtained by lowering or raising a partial quotient by one (§.~22).

\begin{statement}[Worked example: $N = 3$, $n = 2$ (§§.~10--13, pp.~8--11)]
Here $a = b = 1$ and $\tan\Ph = \sqrt2$, so $\Ph = 54^\circ\,44'\,8.19''$ in Euler's reading
(exactly $54.7356103\ldots^\circ$). Euclid's algorithm on $64800000/19704819$ gives the partial
quotients $3, 3, 2, 6, 1, 4, 8, 13, \dots$ and the fractions
\[
\tfrac10,\ \tfrac31,\ \tfrac{10}3,\ \tfrac{23}7,\ \tfrac{148}{45},\ \tfrac{171}{52},\
\tfrac{832}{253},\ \dots
\]
\begin{itemize}
\item $\lambda = 1$ and $\lambda = 3$ give $3 = 1^2 + 2\cdot1^2$ and $27 = 5^2 + 2\cdot1^2$.
\item $\lambda = 10$ gives $3^{10} = 241^2 + 2\cdot22^2$: the quotient $2$ that follows
$\frac{10}{3}$ is small, and $B$ is not.
\item $\lambda = 23$, which comes before the quotient $6$, gives
\[
3^{23} = 306773^2 + 2\cdot4093^2 .
\]
Here $23\Ph = 180^\circ - 1^\circ\,4'\,52''$, and Euler obtains $A$ and $B$ from the logarithms
of $\cos 23\Ph$, $\sin 23\Ph$ and $3^{23/2}$. The identity is exact.
\end{itemize}
Euler concludes that the later fractions give still larger values of $B$, which his tables are
not precise enough to find (§.~13). In the companion problem, $\frac{10}{3}$ gives $\lambda = 5$
and $3^5 = 1^2 + 2\cdot11^2$ (§.~21).
\end{statement}

The reading of the angle limits Euler's quotients. For $n = 2$ the first six quotients of the
exact $\pi/\arctan\sqrt2$ are Euler's, $3, 3, 2, 6, 1, 4$; the seventh is $7$, not~$8$. The
fractions he lists up to $\frac{832}{253}$ are therefore convergents of the exact number. The
next one, $\frac{6827}{2076}$, is still a convergent. The exact quotients $7, 1$ give
$\frac{7\cdot832 + 171}{7\cdot253 + 52} = \frac{5995}{1823}$ and then
$\frac{5995 + 832}{1823 + 253} = \frac{6827}{2076}$; Euler's single quotient $8$ gives
$\frac{8\cdot832 + 171}{8\cdot253 + 52} = \frac{6827}{2076}$ at once, since $(a + 1)p_k +
p_{k-1} = (ap_k + p_{k-1}) + p_k$. He skips $\frac{5995}{1823}$ and lands on the next
convergent. The fraction after, $\frac{89583}{27241}$, is not a convergent. He makes no use of
these fractions.

\section{The case \texorpdfstring{$N = 2$, $n = 7$}{N = 2, n = 7}}\label{sec:seven}

\subsection{What Euler computes}

\paragraph{The list (§§.~3--4, pp.~4--5).} Euler first lists $2^\lambda = x^2 + 7y^2$ for
$\lambda = 3, \dots, 10$, with $(x, y) = (1,1), (3,1), (5,1), (1,3), (11,1), (9,5), (13,7),
(31,3)$. He then states the special question: for which $x$ is $x^2 + 7$ a power of two? He names
$x = 3, 5, 11$, says that no other case occurs up to $x = 181$ (\q{alius casus non occurrit},
p.~5), and gives $181^2 + 7 = 2^{15}$. The case $x = 1$ appears in the list of §.~3 but is not
named in §.~4. The problem, he says, needs a method that finds these cases a priori.

\begin{figure}[ht]
\centering
\includegraphics[width=0.72\textwidth]{fig-p5.png}
\caption{§.~4 of E683 (p.~5 of the 1795 printing): \q{alius casus non occurrit, vsque ad
$x = 181$}. Facsimile from the scan of the Euler Archive~\cite{archive}, straightened and
cleaned.}\label{fig:p5}
\end{figure}

\paragraph{The setting (§.~14, p.~12).} Euler takes $N = 2$, $a = b = \frac12$, $n = 7$, so that
\[
\alpha = \tfrac12\bigl(1 + \sqrt{-7}\bigr), \qquad \alpha\bar\alpha = 2, \qquad
\alpha^\lambda = A_\lambda + B_\lambda\sqrt{-7}, \qquad 2^\lambda = A_\lambda^2 + 7B_\lambda^2,
\]
with $2A_\lambda$ and $2B_\lambda$ odd integers. In this normalisation the solutions of $x^2 + 7 =
2^m$ correspond to $B_\lambda = \pm\frac12$, with $m = \lambda + 2$ and $x = |2A_\lambda|$. Euler
uses the correspondence explicitly: he finds $2^5 = (5\frac12)^2 + 7(\frac12)^2$ and multiplies by
four to get $2^7 = 11^2 + 7$ (§.~15). The angle is $\tan\Ph = \sqrt7$, $\Ph = 69^\circ\,17'\,
42.67''$; the exact value is $249462.680\ldots''$, so his reading is truncated, one unit short in the
hundredths of a second.

\paragraph{The continued fraction (§.~15, p.~12).} Euclid's algorithm on $64800000/24946267$ gives
him the quotients
\[
2,\ 1,\ 1,\ 2,\ 16,\ 6,\ 1,\ 2,\ 7,\ 1,\ 6,\ 1,\ 9,\ 11,\ 2
\]
and the fractions
\[
\tfrac10,\ \tfrac21,\ \tfrac31,\ \tfrac52,\ \tfrac{13}5,\ \tfrac{213}{82},\
\tfrac{1291}{497},\ \tfrac{1504}{579}.
\]
The first eight quotients agree with those of the exact number $\pi/\arctan\sqrt7$, whose
quotients continue $2, 13, 1, 1, 3, \dots$; Euler's ninth and later quotients differ because
of the rounding of~$\Ph$. All the fractions he prints are convergents of the exact number. The quotient after $\frac{13}{5}$ is
$16$; the printing has \q{10} once in §.~16, a misprint that the same section corrects.

\paragraph{The solutions (§§.~15--16, pp.~12--13).} The numerators $1, 2, 3, 5, 13$ of the first
five fractions are exactly the exponents $\lambda = m - 2$ of the five solutions
of~\eqref{eq:rn}:
\[
\begin{array}{c|ccccc}
\lambda & 1 & 2 & 3 & 5 & 13\\\hline
2^{\lambda+2} = x^2 + 7 & 1 + 7 & 9 + 7 & 25 + 7 & 121 + 7 & 181^2 + 7
\end{array}
\]
Euler says that the first fractions give \q{casus notissimi} (p.~12) and works out two of them by
logarithms: $\lambda = 5$, with $5\Ph = 360^\circ - 13^\circ\,31'\,26.65''$, gives $A = 5.5$, $B =
0.5$; $\lambda = 13$, with $13\Ph \equiv 0^\circ\,50'\,14.71'' \pmod{180^\circ}$, gives $A =
90.5$ and $B = 0.49999 = 0.5$, whence $2^{15} = 181^2 + 7$. He attributes the smallness of $B$ to
the large quotient $16$ that follows $\frac{13}{5}$ (§.~16).

\subsection{What Euler claims}

\begin{figure}[ht]
\centering
\includegraphics[width=0.72\textwidth]{fig-p13-14.png}
\caption{The claim of §.~17 (pp.~13--14 of the 1795 printing): \q{satis tuto affirmare licet, in
maioribus potestatibus binarii nullas amplius occurrere, quae sint formae $A^2 + 7$}. Facsimile
from the scan of the Euler Archive~\cite{archive}, straightened and cleaned; the two pieces are
the foot of p.~13 and the head of p.~14.}\label{fig:p13}
\end{figure}

\begin{statement}[§.~17 (pp.~13--14) and §.~18 (p.~14), read]
Euler says that from the following fractions no case with $B = \frac12$ or $B = 1$ can arise
unless the quotients written above them are much larger still; since they are not, it can be
affirmed quite safely (\q{satis tuto affirmare licet}) that among the higher powers of two none
occurs (\q{nullas amplius occurrere}) of the form $A^2 + 7$.

He illustrates this with the next fraction, $\frac{213}{82}$, which comes before the quotient~$6$.
From $213\Ph \equiv -0^\circ\,7'\,31.29'' \pmod{360^\circ}$ he computes $\log A$ and $\log B$ and
concludes (§.~18) that $A$ has $33$ figures and $B$, though relatively small, $29$; such numbers
cannot be read from the tables, and higher powers can be expected to give even larger~$B$.
\end{statement}

Euler thus gives the completeness of the list $x = 1, 3, 5, 11, 181$ as a safe conclusion, not
as a proof. His figure counts are right: exactly,
\begin{align*}
2A_{213} &= 229468725958319158219369801888235,\\
|2B_{213}| &= 188846628782145871836074906593,
\end{align*}
so $|A_{213}|$ and $|B_{213}|$ have $33$ and $29$ digits before the decimal point. The printed sums
for $\log A$ and $\log B$ keep the $+10$ of the tabular logarithms. His $\log B$ is $0.0021$ too
large, and the cause is the angle, not the tables: the $0.01''$ by which $\Ph$ is short, multiplied
by $213$, makes $213\Ph$ fall $7'\,31.29''$ short of $360^\circ$ instead of the exact
$7'\,29.12''$, and the logarithm of the sine of so small an angle moves with it. The count of
figures is not affected.

\subsection{Euler's claims set beside the theorem}

The equivalence between solutions and the condition $B_\lambda = \pm\frac12$ holds in both
directions. Euler uses one direction. The other is the first step of Nagell's proof.

\begin{proposition}\label{prop:factor}
Let $\alpha = \frac12(1 + \sqrt{-7})$. If $x^2 + 7 = 2^m$ with $x \ge 1$, then $m \ge 3$ and
$\frac12(x + \sqrt{-7}) = \pm\alpha^{m-2}$ or $\pm\bar\alpha^{m-2}$. Hence $B_{m-2} = \pm\frac12$.
Conversely, $B_\lambda = \pm\frac12$ gives the solution $x = |2A_\lambda|$, $m = \lambda + 2$.
\end{proposition}

\begin{proof}
The ring of integers of $\mathbb Q(\sqrt{-7})$ is $\mathbb Z[\alpha]$, whose elements are the
$\frac12(u + v\sqrt{-7})$ with $u \equiv v \pmod 2$. It is a principal ideal domain, its units
are $\pm1$, and $2 = \alpha\bar\alpha$ with $\alpha$, $\bar\alpha$ prime and not associate. Since $x^2 + 7$ is even, $x$ is odd, so $x^2 + 7 \equiv 0 \pmod 8$ and $m \ge 3$; the number $\beta = \frac12(x + \sqrt{-7})$
lies in $\mathbb Z[\alpha]$ and has norm $2^{m-2}$. If both $\alpha$ and $\bar\alpha$ divided
$\beta$, then $2$ would divide $\beta$, but $\beta/2 = \frac14(x + \sqrt{-7})$ is not integral.
Hence $\beta$ is $\pm\alpha^{m-2}$ or $\pm\bar\alpha^{m-2}$, and the coefficient of $\sqrt{-7}$
gives $B_{m-2} = \pm\frac12$. The converse is $2^{\lambda + 2} = 4A_\lambda^2 + 28B_\lambda^2$.
\end{proof}

Euler does not discuss this direction. He asks for the powers whose $B$ is least, and so his
search could only miss a solution if one did not come from a power of~$\alpha$; the proposition
shows that none does. It covers $x = 3$, $m = 4$ ($\lambda = 2$, $B_2 = \frac12$) like the
other four solutions; Nagell treats even exponents apart only because his congruence argument
below needs an odd exponent.

\begin{proposition}\label{prop:convergent}
Let $\Ph = \arctan\sqrt7$, let $\lambda \ge 7$ with $B_\lambda = \pm\frac12$, and let $i$ be the
integer nearest to $\lambda\Ph/\pi$. Then $\lambda/i$ is a convergent $p_k/q_k$ of $\pi/\Ph$,
with $\lambda = p_k$ and $i = q_k$, and
\begin{equation}\label{eq:quotient}
(a_{k+1} + 2)\,q_k > \frac{2^{p_k/2 + 2}\,\Ph}{\pi\sqrt7},
\end{equation}
where $a_{k+1}$ is the partial quotient that follows $p_k/q_k$.
\end{proposition}

\begin{proof}
The number $\Ph/\pi$ is irrational: otherwise $\alpha/\bar\alpha = e^{2i\Ph}$ would be a root of
unity in $\mathbb Q(\sqrt{-7})$, that is $\pm1$, and it is not. So the continued fraction of
$\pi/\Ph$ is infinite. Put $\theta = \lambda\Ph - i\pi$, so $|\theta| \le \pi/2$. By~\eqref{eq:AB} with $N = 2$, $n = 7$,
$|\sin\theta| = |\sin\lambda\Ph| = \sqrt7/2^{\lambda/2+1}$. Since $|\theta| \le
\frac\pi2|\sin\theta|$ on $[-\frac\pi2, \frac\pi2]$,
\[
\Bigl|\frac\pi\Ph - \frac\lambda i\Bigr| = \frac{|\theta|}{i\Ph}
\le \frac{\pi\sqrt7}{2^{\lambda/2+2}\, i\, \Ph}.
\]
As $i \le \lambda\Ph/\pi + \frac12$, the right-hand side is less than $1/(2i^2)$ as soon as
$\sqrt7(\lambda\Ph + \pi/2) < 2^{\lambda/2+1}\Ph$, which holds for $\lambda = 7$ ($26.6 < 27.4$)
and then for every larger $\lambda$: going from $\lambda$ to $\lambda + 1$ adds $\sqrt7\,\Ph <
3.3$ to the left side and multiplies the right side by $\sqrt2$, which adds at least
$(\sqrt2 - 1) \cdot 27.4 > 11$. By Legendre's criterion (if $|x - p/q| < 1/(2q^2)$ then $p/q$ is
a convergent of~$x$), the reduced fraction $p_k/q_k$ of $\lambda/i$ is a convergent. Write $\lambda
= dp_k$, $i = dq_k$, so that $p_k\Ph - q_k\pi = \theta/d$.

We show $d = 1$. The numbers $2A_\mu$ and $2B_\mu$ are odd for every $\mu \ge 1$: they have the
same parity, and if both were even, $\alpha^\mu$ would lie in $\mathbb Z[\sqrt{-7}] = \mathbb Z +
2\mathbb Z[\alpha]$, so $\alpha^\mu \equiv c \pmod 2$ for an integer~$c$; as $\alpha$ divides
both $\alpha^\mu$ and~$2$, it would divide~$c$, so $c$ would be even and $\bar\alpha$ would divide
$\alpha^\mu$, which it does not. Hence $|B_{p_k}| \ge \frac12$. On the other hand, by~\eqref{eq:AB}
and $|\sin x| \le |x|$,
\[
|B_{p_k}| = \frac{2^{p_k/2}\,|\sin(\theta/d)|}{\sqrt7} \le \frac{2^{p_k/2}\,|\theta|}{d\sqrt7}
\le \frac{\pi}{d\,2^{(d-1)p_k/2 + 2}},
\]
which for $d \ge 2$ is at most $\pi/2^{3.5} < \frac12$. So $d = 1$.

For any convergent, $|\pi/\Ph - p_k/q_k| > 1/\bigl(q_k(q_{k+1} + q_k)\bigr)$,
and $q_{k+1} \le (a_{k+1} + 1)q_k$. Combining with the bound above,
\[
\frac{1}{(a_{k+1}+2)\,q_k^2} < \frac{\pi\sqrt7}{2^{\lambda/2+2}\,d\,q_k\,\Ph},
\]
which, with $d = 1$ and $\lambda = p_k$, is~\eqref{eq:quotient}.
\end{proof}

For $\lambda \le 6$ the solutions are $\lambda = 1, 2, 3, 5$, the numerators of $\frac10$,
$\frac21$, $\frac31$, $\frac52$. (For $\lambda = 1$ the nearest integer $i$ is $0$, and the fraction is $\frac10$.) So for this
equation Euler's statement of §.~8 is right: the exponent of every case with $B = \pm\frac12$ is
the numerator of a convergent of $\pi/\Ph$. Euler printed the first eight of them.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[width=0.9\textwidth, height=5cm, xmin=0, xmax=300, ymin=-4, ymax=152,
  xlabel={$\lambda$}, ylabel={$\log_2 |2B_\lambda|$}, tick label style={font=\small},
  label style={font=\small}]
\addplot[only marks, mark=*, mark size=0.6pt, gray] coordinates {(1,0.00) (2,0.00) (3,0.00) (4,1.58) (5,0.00) (6,2.32) (7,2.81) (8,1.58) (9,4.09) (10,3.46) (11,4.52) (12,5.49) (13,0.00) (14,6.51) (15,6.48) (16,6.54) (17,8.08) (18,6.41) (19,8.84) (20,9.29) (21,8.16) (22,10.59) (23,9.92) (24,11.05) (25,11.98) (26,7.50) (27,13.02) (28,12.95) (29,13.08) (30,14.58) (31,12.81) (32,15.35) (33,15.78) (34,14.74) (35,17.09) (36,16.37) (37,17.57) (38,18.47) (39,14.58) (40,19.52) (41,19.42) (42,19.61) (43,21.08) (44,19.21) (45,21.86) (46,22.26) (47,21.31) (48,23.59) (49,22.83) (50,24.09) (51,24.97) (52,21.50) (53,26.03) (54,25.90) (55,26.15) (56,27.57) (57,25.60) (58,28.38) (59,28.74) (60,27.88) (61,30.09) (62,29.28) (63,30.61) (64,31.46) (65,28.32) (66,32.54) (67,32.37) (68,32.68) (69,34.07) (70,31.97) (71,34.89) (72,35.23) (73,34.44) (74,36.60) (75,35.73) (76,37.13) (77,37.95) (78,35.08) (79,39.04) (80,38.84) (81,39.22) (82,40.56) (83,38.34) (84,41.40) (85,41.71) (86,41.01) (87,43.10) (88,42.18) (89,43.65) (90,44.44) (91,41.80) (92,45.55) (93,45.31) (94,45.75) (95,47.06) (96,44.69) (97,47.91) (98,48.19) (99,47.56) (100,49.60) (101,48.63) (102,50.17) (103,50.92) (104,48.50) (105,52.05) (106,51.78) (107,52.28) (108,53.55) (109,51.02) (110,54.42) (111,54.67) (112,54.12) (113,56.10) (114,55.07) (115,56.69) (116,57.41) (117,55.17) (118,58.56) (119,58.25) (120,58.81) (121,60.05) (122,57.34) (123,60.93) (124,61.15) (125,60.67) (126,62.60) (127,61.51) (128,63.21) (129,63.90) (130,61.82) (131,65.06) (132,64.72) (133,65.34) (134,66.54) (135,63.62) (136,67.44) (137,67.63) (138,67.22) (139,69.10) (140,67.95) (141,69.72) (142,70.39) (143,68.45) (144,71.57) (145,71.19) (146,71.87) (147,73.04) (148,69.86) (149,73.95) (150,74.11) (151,73.77) (152,75.59) (153,74.39) (154,76.24) (155,76.88) (156,75.08) (157,78.07) (158,77.65) (159,78.39) (160,79.53) (161,76.05) (162,80.46) (163,80.59) (164,80.32) (165,82.09) (166,80.82) (167,82.76) (168,83.36) (169,81.69) (170,84.58) (171,84.12) (172,84.92) (173,86.02) (174,82.15) (175,86.97) (176,87.07) (177,86.87) (178,88.59) (179,87.25) (180,89.27) (181,89.85) (182,88.30) (183,91.08) (184,90.58) (185,91.45) (186,92.52) (187,88.10) (188,93.48) (189,93.55) (190,93.41) (191,95.09) (192,93.68) (193,95.79) (194,96.34) (195,94.90) (196,97.58) (197,97.04) (198,97.97) (199,99.01) (200,93.70) (201,99.99) (202,100.03) (203,99.95) (204,101.59) (205,100.10) (206,102.31) (207,102.82) (208,101.49) (209,104.08) (210,103.51) (211,104.50) (212,105.50) (213,97.25) (214,106.50) (215,106.50) (216,106.49) (217,108.09) (218,106.51) (219,108.82) (220,109.31) (221,108.07) (222,110.59) (223,109.97) (224,111.02) (225,111.99) (226,106.27) (227,113.01) (228,112.98) (229,113.03) (230,114.58) (231,112.92) (232,115.33) (233,115.79) (234,114.65) (235,117.09) (236,116.42) (237,117.54) (238,118.48) (239,113.89) (240,119.51) (241,119.45) (242,119.57) (243,121.08) (244,119.33) (245,121.85) (246,122.28) (247,121.23) (248,123.59) (249,122.88) (250,124.07) (251,124.98) (252,121.01) (253,126.02) (254,125.93) (255,126.11) (256,127.58) (257,125.72) (258,128.36) (259,128.76) (260,127.80) (261,130.09) (262,129.34) (263,130.59) (264,131.47) (265,127.94) (266,132.53) (267,132.40) (268,132.64) (269,134.07) (270,132.11) (271,134.87) (272,135.25) (273,134.37) (274,136.59) (275,135.79) (276,137.11) (277,137.96) (278,134.78) (279,139.03) (280,138.88) (281,139.18) (282,140.57) (283,138.49) (284,141.39) (285,141.73) (286,140.93) (287,143.10) (288,142.24) (289,143.63) (290,144.45) (291,141.55) (292,145.54) (293,145.35) (294,145.71) (295,147.06) (296,144.86) (297,147.90) (298,148.21) (299,147.50) (300,149.60)};
\addplot[domain=0:300, samples=2, densely dashed] {x/2};
\addplot[only marks, mark=*, mark size=1.8pt] coordinates {(1,0) (2,0) (3,0) (5,0) (13,0)};
\node[font=\small, anchor=west] (sol) at (axis cs:12,110) {solutions $\lambda = 1, 2, 3, 5, 13$};
\draw[->, thin] (axis cs:14,100) -- (axis cs:8,5);
\node[font=\small, anchor=north] at (axis cs:213,96) {$\lambda = 213$};
\end{axis}
\end{tikzpicture}
\caption{$\log_2 |2B_\lambda|$ for $1 \le \lambda \le 300$, computed exactly. The dashed line is
$\lambda/2$, the size of $|2B_\lambda|$ when $\sin\lambda\Ph$ is not small. A solution of $x^2 + 7 =
2^{\lambda+2}$ is a point at height~$0$; there are five, all with $\lambda \le 13$. The deepest
later dip is Euler's $\lambda = 213$, where $|2B_\lambda|$ still has $29$ digits.}\label{fig:B}
\end{figure}

The inequality~\eqref{eq:quotient} is the modern form of Euler's argument in §.~17. A solution
beyond $\lambda = 13$ would need a partial quotient of size about $2^{p_k/2}/p_k$ right after the
convergent $p_k/q_k$. For $\frac{13}{5}$ the bound asks for $a_{k+1} > 8.5$, and the quotient
is~$16$. For $\frac{213}{82}$ it asks for $a_{k+1} > 8 \cdot 10^{29}$, and the quotient is~$6$.
Euler's \q{satis tuto} is the observation that the quotients he computed are nowhere near so
large. The argument cannot be completed this way: there are infinitely many quotients, Euler
computed fifteen, and only the first eight of those are exact. We know of no result on the
partial quotients of $\pi/\arctan\sqrt7$ that would exclude the remaining cases; no bound on the
partial quotients is known even for~$\pi$. What can be bounded is the quantity
$|\lambda\Ph - i\pi|$ itself: up to a constant factor it is a linear form in the logarithms of
$\alpha/\bar\alpha$ and of~$-1$, and lower bounds for such forms (Baker's method) exclude solutions
beyond an explicit, very large~$\lambda$, the remaining range being searched by computer. This is
the route taken for generalised forms of the equation~\cite{lesoydan}. For $x^2 + 7 = 2^m$
itself it is not needed: Nagell's elementary proof settles the equation completely.

Nagell's proof~\cite{nagell1948,nagell1961} takes another route. In the English version he
writes the equation as $\frac14(x^2 + 7) = 2^y$, so that $y = m - 2$, notes that $y$ can be even
only for $y = 2$, $x = 3$, and supposes $y$ odd and at least~$3$ (the case $y = 1$ is $x = 1$).
Unique factorisation in $\mathbb Q(\sqrt{-7})$ gives, as in Proposition~\ref{prop:factor},
$\alpha^y - \bar\alpha^y = \pm\sqrt{-7}$. The steps that follow are his
\cite[pp.~185--187]{nagell1961}; we add the short justifications he leaves to the reader. (He
wrote this English version, he says, because Chowla, Lewis and Skolem had just treated the same
equation~\cite{cls}.)
\begin{itemize}
\item \emph{The sign.} Since $\alpha^2 - 1 = \bar\alpha^3$, we have $\alpha^2 \equiv 1
\pmod{\bar\alpha^2}$, so $\alpha^y \equiv \alpha$ for odd $y$, while $\bar\alpha^y \equiv 0$
for $y \ge 2$. With $\sqrt{-7} = \alpha - \bar\alpha$, the sign $+$ would give $\alpha \equiv
\alpha - \bar\alpha$, that is $\bar\alpha^2 \mid \bar\alpha$, which is false. So the sign is~$-$.
\item \emph{Modulo $7$.} Expanding by the binomial theorem gives
$-2^{y-1} = \binom y1 - \binom y3 \cdot 7 + \binom y5 \cdot 7^2 - \cdots$, hence
$-2^{y-1} \equiv y \pmod 7$. As $2$ has order $3$ modulo~$7$, this depends only on $y$ modulo
$42$, and its odd solutions are $y \equiv 3, 5, 13 \pmod{42}$.
\item \emph{Lifting.} Let $y_0 \in \{3, 5, 13\}$ be the solution in the class of~$y$, and suppose
$y \ne y_0$; write $y - y_0 = 7^z \cdot 6h$ with $7 \nmid h$. Modulo $7^{z+1}$: the left side
$-2^{y-1}$ equals $-2^{y_0-1}$, because the order of $2$ modulo $7^{z+1}$ divides $6 \cdot 7^z$;
on the right, the terms $\binom y{2k+1} 7^k$ with $2k + 1 > y_0$ are divisible by $7^{z+1}$ (their
numerator contains the factor $y - y_0$, and $7^k$ outweighs the powers of $7$ in $(2k+1)!$, as
Nagell checks in each class), and in the others, each a multiple of~$7$, $y$ may be
replaced by~$y_0$. Comparing with the same identity for $y_0$ gives $y \equiv y_0 \pmod{7^{z+1}}$,
against $7 \nmid h$. So $y = y_0$.
\end{itemize}
Hence $y = 3, 5, 13$, that is $x = 5, 11, 181$. Nagell's argument is algebraic and uses
no approximation of~$\Ph$. Nothing on record says whether Euler could have found such a proof,
but he had the means: in E683 he already computes with $\alpha = \frac12(1 + \sqrt{-7})$ (§.~14), and
in his \emph{Algebra} he makes $ax^2 + cy^2$ a cube by setting $x\sqrt a + y\sqrt{-c}$ equal to
the cube of $p\sqrt a + q\sqrt{-c}$ \cite[part~II, ch.~XII, §§~187--188]{algebra}, the step of
Proposition~\ref{prop:factor}, which he never justified in general and which is valid here
because $\mathbb Z[\alpha]$ is a principal ideal domain. What he did not do was to look at
$\alpha^\lambda - \bar\alpha^\lambda$ modulo~$7$ instead of through the angle~$\Ph$.

\section{What is checked by machine}\label{sec:checked}

The checks are of two kinds: Lean proofs, which are of identities and finite statements, and
Python recomputations, which are numerical checks and not proofs. Neither proves the
Ramanujan--Nagell theorem; the Lean proofs cover the two propositions above. One result thus
appears here in three forms: Euler's prose, the modern statement with Nagell's proof, and a Lean
file. Duminil-Copin and Sander make the same
comparison for the theorem of Galois (Galois's manuscript, lecture notes, a Lean proof from
mathlib), as three balances between rigour and intelligibility~\cite[ch.~4]{dcs}.

\paragraph{Lean.} The Lean file \lean{NumberTheory}{E683} in
\href{https://github.com/Commutator-IO/EulerArchivesProofs}{EulerArchivesProofs}, built on
Mathlib~\cite{mathlib}, formalises the arithmetic statements of the memoir. As in the other files
of that repository, every statement read on a page carries the annotation
\verb|@[euler "E683, p"]|, and the file opens with what the pages state, what it proves, and where
the two differ.
\begin{itemize}
\item The composition identity of §.~1 and the formulas for $N^2, N^3, N^4$, in any commutative
ring (\decl{mul_eq_sq_add_sq}, \decl{pow_two_three_four}, \decl{exists_pow_eq}), and the remark of §.~3
on $N^{\lambda+2}$ (\decl{pow_add_two}).
\item Euler's $A_\lambda$, $B_\lambda$ as an integer recursion \decl{powPair}, with $(a +
b\zeta)^\lambda = A_\lambda + B_\lambda\zeta$ whenever $\zeta^2 = -n$ (\decl{pow_eq_powPair}),
$A_\lambda^2 + nB_\lambda^2 = N^\lambda$ (\decl{powPair_norm}), and the polar form~\eqref{eq:AB}
with $\Phi = \arg(a + b\sqrt{-n})$ (\decl{powPair_polar}).
\item The Euclidean quotients and convergents of §§.~11, 12 and~15 (the principal fractions
of §.~23 among them, but not its secondary ones), with the misprints of §§.~11, 16 and~22 in
corrected form (\decl{quotients_three}, \decl{quotient_misprint},
\decl{quotients_two}, \decl{index_sixteen}, \decl{secondary_misprint}), and every decomposition
of the worked examples (\decl{three_pow_twenty_three}, \decl{two_pow_thirteen}, \dots).
\item For $\lambda = 213$, the exact $A$ and $B$ and Euler's counts of $33$ and $29$ figures
(\decl{lambda_213}, \decl{lambda_213_figures}).
\item For $x^2 + 7 = 2^m$: the five solutions (\decl{solutions_sound}); that they are the only ones
with $m < 256$ (\decl{two_pow_eq_sq_add_seven_iff}, by an integer square root computed in the
kernel for each exponent), which covers $m = 215$, Euler's $\lambda = 213$; and Euler's
statement of §.~4 that no $x$ strictly between $11$ and $181$ works
(\decl{no_solution_between}).
\end{itemize}
A second file, \lean{NumberTheory}{E683Convergents}, proves the two propositions of this note.
\begin{itemize}
\item Proposition~\ref{prop:factor}, in integer form (\decl{sq_add_seven_eq_two_pow}): if
$x^2 + 7 = 2^m$, then $m \ge 3$ and $2|B_{m-2}| = 1$. The proof is an elementary descent,
dividing by $\alpha$ or $\bar\alpha$ according to $x$ modulo~$4$, and does not use that
$\mathbb Z[\alpha]$ is a principal ideal domain.
\item Proposition~\ref{prop:convergent} (\decl{exists_convergent_eq}, annotated
\verb|@[euler "E683, 8"]|): for $\lambda \ge 7$ with $B_\lambda = \pm\frac12$, the fraction
$\lambda/i$, $i$ the integer nearest to $\lambda\Ph/\pi$, is a convergent of $\pi/\Ph$ in lowest
terms. It uses Legendre's criterion as stated in Mathlib (\decl{Real.exists_rat_eq_convergent})
and the bound $\Ph > \pi/3$ in place of a numerical value of~$\Ph$. Joined with the first,
it gives that $m - 2$ is the numerator of a convergent for every solution with $m \ge 9$
(\decl{exists_convergent_of_sq_add_seven}).
\end{itemize}
The inequality~\eqref{eq:quotient} on the next partial quotient, the cases $\lambda \le 6$ and the
table of Appendix~\ref{sec:table} are not formalised.
The Ramanujan--Nagell theorem itself is not in Mathlib and is not proved in the file; a complete
formal proof in Lean~4 has been given by Banwait~\cite{banwait}. Apart from Proposition~\ref{prop:convergent}, nothing is proved about the continued fraction of
the irrational number $\pi/\Phi$ (Euler's two integer fractions are its decimal
approximations). The links point to commit \texttt{\leancommit} of the repository.

\paragraph{Python.} The following were recomputed in exact integer arithmetic, or with $400$
digits of precision for the angles, during the transcription and for this note.
\begin{itemize}
\item Every identity of the memoir: the formulas for $N^2, N^3, N^4$ and the composition identity
(§.~1), the list of §.~3, $3^{10} = 241^2 + 2\cdot22^2$, $3^{23} = 306773^2 + 2\cdot4093^2$,
$3^5 = 1 + 2\cdot11^2$, $2^{15} = 181^2 + 7$, $2^{11} = 5^2 + 7\cdot17^2$.
\item Euclid's algorithm on Euler's two fractions $64800000/19704819$ and $64800000/24946267$, and
all the convergents he prints. The table of §.~11 has a misprinted quotient ($9$ for~$2$), and the
secondary fraction $\frac{85}{38}$ of §.~22 should be $\frac{125}{38}$. In the second table of
§.~23 the lowered fraction under $\frac52$ should be $\frac21$, and $\frac83$ belongs under
$\frac{13}{5}$; this does not change the exponents $\lambda = 1, 4, 9$ he draws from it. All three
are marked in the transcription.
\item The exact continued fractions of $\pi/\arctan\sqrt2$ and $\pi/\arctan\sqrt7$, compared with
Euler's (Section~\ref{sec:method} and~\ref{sec:seven}).
\item The exact $A_{213}$ and $B_{213}$, and their numbers of digits.
\item The solutions of $x^2 + 7 = 2^m$ for $3 \le m \le 20000$, by integer square roots: only
$m = 3, 4, 5, 7, 15$.
\item The inequality used in the proof of Proposition~\ref{prop:convergent} for $7 \le \lambda <
2000$, and the bound~\eqref{eq:quotient} at the first nine convergents with $p_k \ge 7$
(Appendix~\ref{sec:table}).
\end{itemize}
Euler's seven-figure logarithms are sometimes off in the last places: by $49$ units in the
seventh decimal in §.~13, and by about $2100$ units in §.~17, where the angle is the cause. The
integers he draws from them are right.

\section{What we searched in the earlier literature}\label{sec:lit}

We have looked for earlier accounts of what E683 says about $2^\lambda = x^2 + 7$. The search
is incomplete, and nothing below is a claim of priority. It covered the following sources, each
of which we opened.
\begin{itemize}
\item Dickson's \emph{History}~\cite[vol.~II, ch.~XX, pp.~539--540]{dickson} summarises E683: if
$N = a^2 + nb^2$, then $N^\lambda$ has the form $x^2 + ny^2$, and Euler asks for the least $x$ or
the least $y$; with $a = \sqrt N\cos\phi$, $b\sqrt n = \sqrt N\sin\phi$, the number $B$ is least
when $\lambda$ is close to $k\pi/\phi$. We have found no mention there of the case $N = 2$,
$n = 7$, of the list of powers of two, or of the claim of §.~17.
\item The 1927 edition of Ramanujan's \emph{Collected Papers}~\cite{ramanujan-cp} gives
Question~464 and the reference to the solution of Sanjana and Trivedi; the editors' notes on the
questions (Appendix~I, p.~348) concern only Question~289.
\item The solution of Sanjana and Trivedi~\cite[pp.~227--228]{ramanujan} settles even $n$ by
factoring $(2^m - x)(2^m + x) = 7$. For odd $n = 2m + 1$ it puts $y = 2^m$, reduces the
question to $x^2 - 2y^2 + 7 = 0$, solves this with the continued fraction of $\sqrt2$ and
Lagrange's method, and keeps the solutions in which $y$ is a power of~$2$. It ends with a
calculation showing that no $n \le 75$ gives a further solution. Like Euler's, it is a list and a
finite check with no proof of completeness, and it does not mention Euler.
Berndt's commentary in the 2000 reprint (pp.~394--395) tells the later history: Ljunggren's
problem of 1943, Nagell's solution of 1948, the proof of Skolem, Chowla and Lewis in
1959~\cite{cls}, and the equivalent equation solved by Browkin and Schinzel in 1956. It does not
mention Euler.
\item The OEIS entry A038198~\cite{oeis} (the numbers $k$ with $k^2 + 7$ a power of~$2$) refers
to Ramanujan's question and to later books; it does not mention Euler.
\item The survey of Le and Soydan on the generalised Lebesgue--Ramanujan--Nagell
equation~\cite{lesoydan} begins the history of $x^2 + 7 = 2^n$ with Ramanujan in 1913, Ljunggren
and Nagell. The name of Euler does not occur in it.
\item Banwait's formal proof of the theorem in Lean~4~\cite{banwait} starts from Ramanujan's
question and Nagell's proof. The name of Euler does not occur in it.
\end{itemize}
The reprint of E683 in the \emph{Opera Omnia}~\cite{oo}, edited by Fueter in 1941, was read
at pp.~221--234. It has three footnotes: one by Fueter at §.~5 (\q{Numerus $n$ positivus esse
oportet}), and two at §.~13, signed with the initials A.~M., which correct two logarithms. It puts
right without comment the misprints of §§.~11, 16 and~22, and rearranges the table of §.~23,
where the moved fraction is printed in square brackets, $[\frac83]$. It says nothing
on §§.~4 and~17. In the sources above, then, we have found no mention of Euler's list of the five powers, or of his statement that there are no
others. This covers only the sources listed; the later literature on the equation has not been
searched exhaustively. Our account of Ljunggren's problem of 1943 and of the papers of 1948 and
1959 rests on Nagell's paper of 1961 and on Berndt's commentary: those three papers were not
seen.

\section{Conclusion}

In E683 Euler finds the powers of $N = a^2 + nb^2$ of the form $x^2 + ny^2$ with $y$ small by
approximating $\pi/\arctan(b\sqrt n/a)$ with continued fractions. For $N = 2$, $n = 7$ the first
five convergents give the exponents of the five powers of two of the form $x^2 + 7$, and Euler
states that there are no others, basing this on the sizes of the partial quotients that follow
$\frac{13}{5}$ and $\frac{213}{82}$. The statement is true: it is the Ramanujan--Nagell theorem,
first proved by Nagell in 1948. His assertion that the method finds every case with $B = 1$ is true for this equation, and the
reasoning he gives in §.~17 becomes, in modern terms, the inequality~\eqref{eq:quotient}. What
the method does not give, and what Nagell supplied by an algebraic argument, is a reason why the
later partial quotients stay small enough.

Twelve passages of the transcription, those this note relies on, have been checked against the
scan by the author; the rest has not.

\appendix
\section{Euler's test on the exact convergents}\label{sec:table}

Proposition~\ref{prop:convergent} turns Euler's argument of §.~17 into a test that can be run on
the exact continued fraction of $\pi/\Ph$, whose quotients begin $2, 1, 1, 2, 16, 6, 1, 2, 2, 13,
1, 1, 3, \dots$ (Euler's first eight agree; his ninth, $7$, should be~$2$). A solution with
$\lambda = p_k \ge 7$ needs the next quotient $a_{k+1}$ to exceed the bound of~\eqref{eq:quotient},
$2^{p_k/2+2}\Ph/(\pi\sqrt7\,q_k) - 2$. The table gives it for the first nine convergents with
$p_k \ge 7$, computed with $300$ digits.
\begin{center}\small
\begin{tabular}{rrrl}
\toprule
$p_k$ & $q_k$ & $a_{k+1}$ & bound on $a_{k+1}$\\
\midrule
$13$ & $5$ & $16$ & $8.54$\\
$213$ & $82$ & $6$ & $8.1\cdot10^{29}$\\
$1291$ & $497$ & $1$ & $2.4\cdot10^{191}$\\
$1504$ & $579$ & $2$ & $2.4\cdot10^{223}$\\
$4299$ & $1655$ & $2$ & $4.1\cdot10^{643}$\\
$10102$ & $3889$ & $13$ & $4.8\cdot10^{1516}$\\
$135625$ & $52212$ & $1$ & $4.4\cdot10^{20408}$\\
$145727$ & $56101$ & $1$ & $1.3\cdot10^{21929}$\\
$281352$ & $108313$ & $3$ & $2.7\cdot10^{42342}$\\
\bottomrule
\end{tabular}
\end{center}
Only $\frac{13}{5}$ passes, and it gives $2^{15} = 181^2 + 7$. With Proposition~\ref{prop:convergent},
the table excludes every solution with $7 \le \lambda \le 281352$ other than $\lambda = 13$, that is
every $m$ up to $281354$ beyond the five known ones. This is Euler's \q{satis tuto} carried out on
nine exact quotients instead of two approximate ones. The computation is numerical and has not
been certified. Like Euler's, it stops at a bound, which grows exponentially with the number of
quotients computed but stays finite; only Nagell's proof closes the question.

\end{document}